\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=438pt,textheight=644pt,centering,
            headheight=14pt,headsep=16pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{24,58,88}
\usepackage[unicode,bookmarksnumbered,colorlinks,allcolors=linkink]{hyperref}
\hypersetup{
  pdflang={en},
  pdftitle={Bounding the distillation threshold for the qutrit Strange state by Wigner reflection},
  pdfsubject={Upper bounds on magic state distillation under stabilizer operations},
  pdfkeywords={qutrit, magic state distillation, Wigner function, stabilizer protocol, bound magic}
}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}

\newcommand{\FF}{\mathbb F_3}
\newcommand{\CC}{\mathbb C}
\newcommand{\HH}{\mathcal H}
\newcommand{\RR}{\mathcal R}
\newcommand{\adj}{^{\dagger}}
\newcommand{\trans}{^{\mathsf T}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\proj}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\ps}{p_\star}
\newcommand{\rs}{r_\star}
\newcommand{\fs}{f_\star}
\newcommand{\rhos}{\rho_{\ps}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\conv}{conv}

\title[Wigner reflection and Strange-state distillation]{Bounding the distillation threshold for the\\
qutrit Strange state by Wigner reflection}
\date{}

\begin{document}

\begin{abstract}
We lower the upper bound on the depolarizing noise threshold for
distilling the qutrit Strange state from $3/5$ to
$p_\star=3/(2+\sqrt2+\sqrt3)=0.582947\ldots$.
For input noise $p\ge p_\star$, every postselected stabilizer protocol
has squared fidelity at most $1-2p_\star/3=0.611368\ldots$ with a single
Strange state, regardless of the number of inputs. At $p=p_\star$,
keeping one input attains the bound. For every $p\ge p_\star$, no fixed pure
nonstabilizer state on any finite number of qutrits is distillable
from these inputs: the squared fidelity with $m$ copies of any such
target $\psi$ is at most $c_\psi^m$ for some $c_\psi<1$.
We completely characterize the optimal branches without a catalyst:
one input is forwarded up to a Clifford preserving the Strange ray,
and the remaining inputs affect only the success probability.
Both fidelity bounds persist with an independent finite catalyst
whose marginal is returned exactly on average over successes and failures.
The threshold bound is optimal within the class of nontrivial
symplectic-equivariant invertible linear Wigner mixing tests on
arbitrarily many copies, even after convexification.
The interval $[p_\star,3/5)$ rules out distillation arbitrarily close
to $3/5$ from below and gives Wigner-negative bound magic states outside
the convex set of de Silva and Zurel. The proof uses positivity under
Wigner reflection on two copies. The actual distillation threshold
remains open.
\end{abstract}

\maketitle

\section{Introduction}

Magic state distillation turns noisy resource states into nearly pure
ancillas for implementing gates outside the Clifford group \cite{BK}.
How much noise can the input tolerate if we allow arbitrarily many copies
and place no lower bound on the probability of success? We study this
question for the qutrit Strange state \cite{VMGE} under depolarizing noise,
\begin{equation}\label{eq:source}
 \ket S=\frac{\ket1-\ket2}{\sqrt2},\qquad P=\proj S,\qquad
 \rho_p=(1-p)P+p\,\frac{I}{3},\qquad 0\le p\le1.
\end{equation}
We call a target \emph{distillable} from $\rho_p$ if finite stabilizer
protocols on tensor powers of $\rho_p$ can approximate it arbitrarily
well in trace distance, conditional on events of positive probability.
The Strange-state threshold $p_{\mathrm{dist}}$ is the supremum of such
$p$ for the target $P$. Randomly replacing inputs by $I/3$ can only add
noise, so distillability at any $p$ implies it at every smaller value.

The ternary Golay code achieves a threshold of about $0.387$
\cite{Golay}. In the other direction, nonnegativity of the discrete Wigner
function rules out distillation for $p\ge3/4$ \cite{VFGE}. De Silva and
Zurel \cite[Sec.~4]{DZ} lowered this upper bound to $3/5$ and asked whether
distillation is possible arbitrarily close to $3/5$ from below.
Prakash and Zurel \cite[p.~2]{PZ} also identified the improvement of this
bound as an open problem in their study of code thresholds.

The difficulty is visible already on one input. At noise $p=3/5$ the
best attainable squared fidelity with $\ket S$ is itself $3/5$
\cite[Cor.~4.2]{DZ}. At any smaller $p$, keeping one copy gives squared
fidelity $1-2p/3>3/5$. An obstruction below $3/5$ must therefore allow a
higher output fidelity. We prove such an obstruction on $[\ps,3/5)$, with
\begin{equation}\label{eq:constants}
 \ps=\frac{3}{2+\sqrt2+\sqrt3}=0.582947\ldots,\qquad
 \fs=1-\frac{2\ps}{3}=0.611368\ldots .
\end{equation}

We allow stabilizer mixtures as ancillas, joint Clifford unitaries,
full spectral measurements of Paulis, discards, classical randomness
and feedforward. We normalize the output $\sigma$ conditional on any
event of positive probability. By fidelity with a pure target of projector
$Q$ we mean the squared fidelity $\Tr(\sigma Q)$.

\subsection*{Main contributions}
Beyond lowering the noise threshold upper bound from $3/5$ to $\ps$,
we establish four structural results that hold without any restriction
on the number of input copies or any positive lower bound on the
success probability.
\begin{enumerate}
\item \textbf{Undistillability for every fixed pure nonstabilizer target.}
For $p\ge\ps$, no pure nonstabilizer state on a fixed finite number
of qutrits can be distilled from $\rho_p$. Fidelity with $m$ copies
of any such target decays at least exponentially
(Theorem~\ref{thm:main}).
\item \textbf{Rigidity of every optimal branch.}
At $p=\ps$, the fidelity ceiling $\fs$ is attained by keeping one input.
Without a catalyst, every refined successful branch attaining $\fs$
forwards just one input up to a Clifford preserving the Strange ray;
the other inputs contribute only to its probability.
At $p>\ps$ equality is impossible
(Theorems~\ref{thm:main} and~\ref{thm:rigid}).
\item \textbf{Robustness to exact-return quantum catalysis.}
Both fidelity bounds, including the equality condition for the
Strange-state bound, persist with an independent finite catalyst
whose marginal is returned exactly after averaging over all outcomes,
including failures. Correlations with the output and outcome record
are allowed (Theorem~\ref{thm:catalyst}).
\item \textbf{Optimality within linear Wigner mixing tests.}
No nontrivial symplectic-equivariant invertible linear mixing test on
any finite number of Wigner copies can include $\rho_p$ for $p<\ps$,
even in the convex hull of its passing states.
Consequently two-copy reflection gives the best threshold upper bound
obtainable by this class of tests (Theorem~\ref{thm:limit}).
\end{enumerate}
The last conclusion concerns the method, not the value of the
distillation threshold itself.

\begin{theorem}\label{thm:main}
Let $\ps\le p\le1$ and $N\ge1$. Let $\sigma$ be any conditional output of a
finite stabilizer protocol on $\rho_p^{\otimes N}$.
\begin{enumerate}
\item For every fixed pure nonstabilizer state $\ket\psi$ on $n$ qutrits
there is a constant $c_\psi<1$, depending only on $\psi$, such that
for an output of $mn$ qutrits
\begin{equation}\label{eq:target}
 \Tr\bigl(\sigma\,(\proj\psi)^{\otimes m}\bigr)\le c_\psi^m
 \qquad(m\ge1).
\end{equation}
\item For a single output qutrit,
\begin{equation}\label{eq:fidelity}
 \bra S\sigma\ket S\le\fs .
\end{equation}
Equality holds precisely when $p=\ps$ and $\sigma=\rhos$.
\end{enumerate}
\end{theorem}

Measuring $\{Q,I-Q\}$ gives $\tfrac12\norm{\sigma-Q}_1\ge
1-\Tr(\sigma Q)$ for a pure target $Q$. Thus \eqref{eq:target}
keeps all outputs a positive distance from each fixed pure nonstabilizer target.

Let $F_{\mathrm{opt}}(p)$ be the supremum of the single-output fidelity
with $\ket S$ over all input counts and all such protocols. Keeping
one input gives the lower bound in
\begin{equation}\label{eq:gap}
 3/5<1-2p/3\le F_{\mathrm{opt}}(p)\le\fs<1
                        \qquad(\ps\le p<3/5).
\end{equation}
For example, at $p=0.59$ one input has fidelity $0.60666\ldots$ and
no protocol can exceed $0.611368\ldots$. Thus $p_{\mathrm{dist}}\le\ps$.
For $p\ge3/5$ the earlier fidelity ceiling $3/5$ remains stronger.

The interval $[\ps,3/5)$ also answers the question in \cite[Sec.~4]{DZ} about
contextual bound magic outside the sets constructed there. Let
$\mathcal C_1$ be the convex hull of the one-qutrit states passing
the test of de Silva and Zurel. They proved
$\max_{\tau\in\mathcal C_1}\Tr(P\tau)=3/5$ \cite[p.~9]{DZ}, a fact we recover in
Section~\ref{sec:limits}. Hence \eqref{eq:gap} places every $\rho_p$
with $\ps\le p<3/5$ outside $\mathcal C_1$. The negative Wigner value at
the origin \eqref{eq:negative} rules out a stabilizer mixture and certifies
contextuality in the Pauli measurement setting of \cite[Sec.~2.2]{DZ},
which allows a maximally mixed ancillary qutrit. These states are
therefore magic, and they are bound since \eqref{eq:target} excludes
distillation to every fixed pure nonstabilizer state.

At $p=\ps$ keeping one input is optimal. In fact, on each optimal
branch one input passes to the output up to a Clifford preserving the
Strange ray. The other inputs affect only the probability of the branch.
To state this precisely, refine a successful event by recording all
operation choices, including the pure components of mixed preparations,
and all measurement outcomes. Measure discarded qutrits in the
computational basis before discarding them. Each resulting branch acts
by a single linear map $K$ on state vectors.

\begin{theorem}\label{thm:rigid}
Under the hypotheses of Theorem~\ref{thm:main}, suppose equality holds
in \eqref{eq:fidelity}. On each refined successful
branch of positive probability, after a permutation of the inputs,
\begin{equation}\label{eq:forward}
                 K=\lambda\, U\otimes\bra\alpha ,
\end{equation}
where $\lambda\ne0$, $U$ is a one-qutrit Clifford with $UPU\adj=P$,
and $\ket\alpha$ is a pure stabilizer state on the other $N-1$ inputs.
The empty register is understood to be $\CC$. Conversely, any such
branch attains equality at $p=\ps$.
\end{theorem}

\subsection*{The method}
We build on the use of invariant families for qubits by Kitzinger,
Eisert and Kunjwal \cite{KEK} and on the two-copy test of de Silva and
Zurel \cite{DZ}. Our test acts on two mathematical copies of the entire
input register, of any size. It reflects one Wigner phase point about the
other. This reflection commutes with identical stabilizer branches on
the two copies and preserves the second marginal. For a pure target,
positivity would force the reflected operator to factor. Only stabilizer
targets have this property, giving a strict norm bound for all other pure
targets (Section~\ref{sec:reflection}).

For the Strange state the decisive calculation takes place on the subspace
of odd joint parity, where swap and parity on one copy anticommute. The
kernel that appears at $p=\ps$ gives both the fidelity inequality
(Section~\ref{sec:parity}) and the restriction on the optimal branch map
(Section~\ref{sec:rigidity}).

The status of ancillary resources matters. Prakash \cite[Prop.~1]{activation}
distills the Strange state from any Wigner-negative qutrit state with
additional consumable Wigner-nonnegative ancillas. In
Section~\ref{sec:catalyst} we apply Luo's catalytic closure principle
\cite{Luo} to show that both fidelity bounds persist if a finite catalyst
is returned with its marginal unchanged on average, including failures.
Theorem~\ref{thm:catalyst} also shows that equality in
\eqref{eq:fidelity} still requires $p=\ps$.

Finally, consider tests that apply the same invertible linear map across
copies to every phase-space coordinate. For each nontrivial test of this
form, even the convex hull of the passing states excludes $\rho_p$ for
$p<\ps$ (Section~\ref{sec:limits}). Thus the two-copy reflection reaches
the limit of this method. The actual threshold remains open.

\section{Reflection on two copies}\label{sec:reflection}

\subsection{Phase points and stabilizer operations}
We recall the discrete Wigner formalism \cite{Gross}, fixing the signs
that will matter for reflection. On $\HH_n=(\CC^3)^{\otimes n}$ write
$D=3^n$ and $V_n=\FF^n\oplus\FF^n$, with $\HH_0=\CC$. For
$u=(q,z)$, $v=(q',z')$ and
$j\in\FF^n$, set
\[
 [u,v]=z\cdot q'-q\cdot z',\qquad
 T_u\ket j=\omega^{z\cdot(j+q/2)}\ket{j+q},\qquad \omega=e^{2\pi i/3}.
\]
Division by two in a label or an exponent takes place in $\FF$.
Direct multiplication gives
\[
 T_uT_v=\omega^{[u,v]/2}T_{u+v},\qquad
 T_u\adj=T_{-u},\qquad \Tr T_u=D\,\mathbf1_{u=0}.
\]
In particular the Weyl operators $T_u$ form an orthogonal basis of the
matrix algebra. The Paulis are the operators $\omega^a T_u$, $a\in\FF$.

Write $A\ket j=\ket{-j}$ for parity and $A_u=T_uAT_u\adj$.
The sum over $z$ in $\sum_{q,z}T_{q,z}\ket j$ selects $q=-2j$, so
$A=D^{-1}\sum_u T_u$. We also have
\begin{equation}\label{eq:phase}
 A_{(q,z)}\ket{q-h}=\omega^{2z\cdot h}\ket{q+h},\qquad
 A_v A_u A_v=A_{2v-u}.
\end{equation}
These Hermitian involutions have trace one. Since $A_u=T_{2u}A$,
we have $\Tr(A_uA_v)=D\,\mathbf1_{u=v}$ and
$\Tr(T_v A_u)=\omega^{[v,u]}$, using $\Tr(T_w A)=1$ for every $w$.
Thus the Wigner function $W_X$ and its Fourier transform $\chi_X$ satisfy
\begin{equation}\label{eq:wigner}
\begin{aligned}
 W_X(u)&=D^{-1}\Tr(A_u X),& X&=\sum_u W_X(u)A_u,\\
 \chi_X(v)&=\Tr(XT_v),& \chi_X(v)&=\sum_u W_X(u)\omega^{[v,u]} .
\end{aligned}
\end{equation}
Both functions factor over tensor products, and $\sum_u W_X(u)=\Tr X$.
In dimension three $A=I-2P$, so
\begin{equation}\label{eq:negative}
 W_{\rho_p}(0)=\frac{4p-3}{9},\qquad
 W_{\rho_p}(u)=\frac{3-p}{18}\quad(u\ne0).
\end{equation}

A Clifford unitary normalizes the Pauli group. Modulo scalar phases,
its action on the labels is additive, hence linear over $\FF$. The
commutator formula makes this action symplectic. The remaining phase is
a character by the multiplication law. Nondegeneracy of $[\cdot,\cdot]$
therefore gives $T_u\mapsto\omega^{[a,Mu]}T_{Mu}$ for a symplectic map
$M$ and some $a$. In particular $A_u\mapsto A_{Mu+a}$.
Conversely, $T_u\mapsto T_{Mu}$ defines a $*$-automorphism for any
symplectic $M$, hence is implemented by a unitary. Indeed the images of
the standard matrix units are matrix units in an orthonormal basis.

A pure stabilizer state is a common eigenvector of the $T_u$ for $u$
in an $n$-dimensional isotropic subspace of $V_n$. Extending a basis of
this subspace to a symplectic basis takes it to the momentum subspace
$\{(0,z)\}$, whose joint eigenvectors are the computational basis vectors.
Thus a Clifford takes any pure stabilizer state to $\ket{0}^{\otimes n}$.
In particular, its Wigner function is uniform on an affine subspace of
size $D$ and zero elsewhere, by \eqref{eq:phase}. Stabilizer ancillas may
be mixtures of such states. The same basis extension takes any nonidentity
Weyl operator to a single-site phase operator. A selective Pauli measurement
has outcome maps $X\mapsto\Pi_b X\Pi_b$ for the full set of spectral
projectors $\Pi_b$. It reduces, up to Cliffords, to projection onto a specified
computational basis outcome on one site. A scalar Pauli has a
deterministic outcome.

For clarity, we recall why the sign in \eqref{eq:negative} also detects
contextuality after adjoining $I/3$ \cite{Delfosse,Howard}. In the global assignment
formulation, a noncontextual model would give a distribution on
assignments $u\mapsto\omega^{g(u)}$ to all two-qutrit Weyl operators,
reproducing the joint outcome probabilities for every commuting set.
Each commuting pair and its product can be jointly measured. Thus $g$
must be additive on commuting pairs, simultaneously almost surely since
there are finitely many pairs. In particular $g(u,a)=g_1(u)+g_2(a)$. For any $u,v\in V_1$ choose
$a,b\in V_1$ with $[a,b]=-[u,v]$. Apply additivity to $(u,a),(v,b)$ and
then to $(-u,a),(-v,b)$. Subtracting and using $g_1(-u)=-g_1(u)$ gives
$g_1(u+v)=g_1(u)+g_1(v)$, since two is invertible. Each assignment on the
first qutrit is therefore a character. Averaging these characters would
make $\chi_{\rho_p}$ the Fourier transform of a probability distribution.
By \eqref{eq:wigner} this distribution must be $W_{\rho_p}$, contradicting
\eqref{eq:negative} when $p<3/4$.

\subsection{The reflection test}
We want a permutation of two phase points that preserves the second
marginal and commutes with translations applied to both copies. Leave
$v$ fixed and send $u$ to $a u+b v$ with $a,b\in\FF$. Invertibility
requires $a\ne0$ and translation covariance requires $a+b=1$. Over
$\FF$ the only nonidentity choice is $a=-1$, $b=2$. This is reflection
of $u$ about $v$.

We use the permutation to test positivity of an operator. It need not
be a physical operation. Define the linear involution on operators on
$\HH_n^{\otimes2}$
by
\begin{equation}\label{eq:reflection}
 \RR_n(A_u\otimes A_v)=A_{2v-u}\otimes A_v,\qquad
 Y_X=\RR_n(X\otimes X).
\end{equation}
We suppress the subscript on $\RR_n$ when the number of qutrits is clear.
This permutation of an orthogonal basis preserves trace, Hermiticity and
the Hilbert--Schmidt inner product. As an involutive isometry it is
self-adjoint. Equation~\eqref{eq:phase} gives another useful expression,
\begin{equation}\label{eq:marginal}
 Y_X=\sum_v W_X(v)\,(A_v X A_v)\otimes A_v,\qquad
 \Tr_1 Y_X=(\Tr X)X.
\end{equation}
We say that a state $X$ \emph{passes} if $Y_X\succeq0$. In this case
$Y_X$ is itself a state. Under the natural
regrouping that pairs the two copies of each register, \eqref{eq:reflection}
gives $\RR_{n+\ell}=\RR_n\otimes\RR_\ell$ and hence
$Y_{X\otimes Z}=Y_X\otimes Y_Z$. We use this regrouping throughout.
Write $\mathcal B_n$ for the convex hull of the passing states on $n$
qutrits. This is a compact set, since positivity is closed, the state
space is compact and the dimension is finite.

\begin{lemma}\label{lem:covariance}
For a refined stabilizer branch $K\colon\HH_n\to\HH_\ell$ and any operator
$Z$ on $\HH_n^{\otimes2}$,
\begin{equation}\label{eq:covariance}
 \RR_\ell\bigl(K^{\otimes2} Z(K\adj)^{\otimes2}\bigr)
 =K^{\otimes2}\RR_n(Z)(K\adj)^{\otimes2}.
\end{equation}
In particular, a normalized branch sends passing states to passing
states whenever it succeeds. The sets $\mathcal B_n$ are closed under
tensor products and conditional stabilizer protocols.
\end{lemma}

\begin{proof}
For a Clifford this follows because every affine map $g$ satisfies
$g(2v-u)=2g(v)-g(u)$. For a pure stabilizer ancilla of projector $Q$,
the product of its two Wigner functions is invariant under reflection of
the first point about the second. Hence $Y_Q=Q\otimes Q$, which proves
the identity for adjoining the ancilla.

For measurement followed by deletion of the measured site, the map on
that site is $\bra b$. By \eqref{eq:phase},
$\bra b A_{(q,z)}\ket b=\mathbf1_{q=b}$. Compression on both copies before
reflection imposes $q=q'=b$. Compression after reflection imposes
$2q'-q=q'=b$, the same condition. Other coordinates are unaffected.
A retained site can be restored by adjoining $\ket b$. These operations
compose, and scalar factors contribute the same multiplier to both sides
of \eqref{eq:covariance}.

If $t=\Tr(KXK\adj)>0$, equation~\eqref{eq:covariance} gives
\[
 Y_{KXK\adj/t}=t^{-2}K^{\otimes2}Y_X(K\adj)^{\otimes2}.
\]
This proves positivity on each branch. We group accepted records by
their sequence of operations and outcomes. Even with a continuous random
seed, there are only countably many such finite sequences. At fixed
register size, pure stabilizer projectors, Paulis and Cliffords modulo
phase each form a finite set. Include the square root of each sequence's
classical weight in its map $K_\gamma$. For the resulting set $\Gamma$
of accepted branches the conditional state is
\[
 \sigma_\Gamma=
  \frac{\sum_{\gamma\in\Gamma}K_\gamma X K_\gamma\adj}
       {\sum_{\gamma\in\Gamma}\Tr(K_\gamma X K_\gamma\adj)} .
\]
It is a mixture of the normalized branch outputs, with weights proportional
to their probabilities. The same conclusion holds for a mixture of passing
inputs by refining the initial choice. Distributing tensor products over
mixtures gives the remaining assertion.
\end{proof}

The distinction between branches and mixtures is essential. Write
$\ket{x,y}=\ket x\otimes\ket y$. Let
$\ket+=3^{-1/2}\sum_{j=0}^2\ket j$ and
$X=t\proj0+(1-t)\proj+$.
The two projectors pass, whereas for $0<t<1$,
\[
             \bra{0,S}Y_X\ket{0,S}=-t(1-t)/3.
\]
Indeed, in \eqref{eq:marginal} the Wigner functions of the two projectors
are uniform on $q=0$ and $z=0$, respectively. On either line
$\bra S A_v\ket S$ is $-1$ at the origin and $1/2$ elsewhere.
The cross term with $A_v\proj0 A_v$ and $z=0$ contributes only at the
origin, and the other cross term sums to zero.

\subsection{Pure targets}
The unchanged second marginal in \eqref{eq:marginal} makes the test
particularly restrictive on pure states.

\begin{proposition}\label{prop:pure}
For a pure state $Q=\proj\psi$, put
$c_\psi=\norm{Y_Q}_{\op}^{1/2}$.
Then $c_\psi\le1$, with equality exactly for stabilizer states. If
$\sigma$ is a convex combination of passing states, then
$\Tr(\sigma Q^{\otimes m})\le c_\psi^m$ whenever the dimensions agree.
\end{proposition}

\begin{proof}
Since $\RR$ is an isometry, $Y_Q$ has Hilbert--Schmidt norm one.
It is Hermitian with trace one.
If its operator norm is one, all but one eigenvalue vanish and the remaining
one is $1$. A positive operator with the pure marginal $Q$ is supported on
$\HH_n\otimes\ran Q$, since its compression to the orthogonal complement
has trace zero. Indeed the squared Hilbert--Schmidt norm of
$Y_Q^{1/2}(I\otimes(I-Q))$ is zero.
Thus $Y_Q=\tau\otimes Q$ for some state $\tau$.
Comparing the coefficients of $A_v$ in the second factor of
\eqref{eq:marginal} gives
\[
                    A_v Q A_v=\tau\qquad(W_Q(v)\ne0).
\]
Fix $w$ in the support of $W_Q$. For every $v$ in this support,
$A_w A_v$ preserves the ray of $\psi$ and is proportional to $T_{2(w-v)}$.
Weyl operators sharing an eigenvector commute, so the differences $w-v$
span an isotropic subspace of dimension at most $n$. The support lies in
one translate of this subspace. It has at least $D$ points because
$\sum_v W_Q(v)=1$ and $|W_Q(v)|\le1/D$. Hence the dimension is $n$.
By the Weyl multiplication law the entire span fixes the ray of $\psi$,
so $\ket\psi$ is a stabilizer state. The converse follows from $Y_Q=Q\otimes Q$
for stabilizer projectors.

For a passing $\sigma$, the isometry and product properties give
\[
 \bigl(\Tr(\sigma Q^{\otimes m})\bigr)^2
      =\Tr\bigl(Y_\sigma Y_Q^{\otimes m}\bigr)
      \le\norm{Y_Q}_{\op}^{m},
\]
since $Y_\sigma$ is a state. Take square roots before averaging over
the mixture.
\end{proof}

An exponential bound on the earlier convex sets of de Silva and Zurel
also follows from \cite[Lemmas 3.9--3.10]{DZ}. The reduced operator
used there factors on product targets. Our purpose is to obtain a
bound for the inputs below $3/5$ that lie outside $\mathcal C_1$.

\section{The Strange state and the odd parity subspace}\label{sec:parity}

On two copies of a single qutrit, let $F$ be the swap and put
\[
        B=I\otimes A,\qquad C=A\otimes A,\qquad C_-=(I-C)/2 .
\]
The key feature of reflection in characteristic three is the exchange
\begin{equation}\label{eq:swap}
   \RR(A\otimes I)=CF,\qquad \RR(CF)=A\otimes I .
\end{equation}
Indeed $F=\frac13\sum_v A_v\otimes A_v$ by orthogonality, as can also be
seen by pairing with $X\otimes Z$ and using $\Tr(F(X\otimes Z))=\Tr(XZ)$.
Since $I=\frac13\sum_v A_v$ and $2v=-v$, we get
\[
 \RR(A\otimes I)=\frac13\sum_v A_{-v}\otimes A_v
       =(A\otimes I)F(A\otimes I)=CF .
\]
Reflection fixes $I,B,C,F$. Both $B$ and $F$ commute with $C$, and
$FBF=A\otimes I=CB$. Thus $B$ and $F$ anticommute on $\ran C_-$.

\subsection{When does the source pass?}
Reparametrize the source by
\begin{equation}\label{eq:r}
 \rho_p=\frac{I-rA}{3-r},\qquad r=\frac{3(1-p)}{3-p},\qquad
 \rs=\frac{\sqrt6-\sqrt2}{2}.
\end{equation}
The $+1$ parity space on one qutrit is $S^\perp$, with projector $E=I-P$.

\begin{lemma}\label{lem:source}
The state $\rho_p$ passes if and only if $p\ge\ps$.
For $p>\ps$ the operator $Y_{\rho_p}$ is positive definite. At $p=\ps$
its kernel is
\begin{equation}\label{eq:kernel}
 L=\{\,\ket{S,e}-\kappa\ket{e,S}:\ket e\in S^\perp\,\},
                       \qquad \kappa=\sqrt2-1 .
\end{equation}
\end{lemma}

\begin{proof}
Equation~\eqref{eq:swap} gives
\begin{equation}\label{eq:source-test}
 (3-r)^2Y_{\rho_p}=I-r(B+CF)+r^2C.
\end{equation}
On the even subspace $C=I$ the right-hand side is bounded below by
$(1-r)^2 I$. On the odd subspace $C=-I$ the operator $B+CF=B-F$ has
matrix
\[
               \begin{pmatrix}1&-1\\-1&-1\end{pmatrix}
\]
on each pair $\ket{S,e},\ket{e,S}$, with $\ket e$ running through an
orthonormal basis of $S^\perp$. Its eigenvalues are $\pm\sqrt2$.
Since $0\le r\le1$, positivity is equivalent to
\[
                1-r^2-\sqrt2\,r\ge0
       \quad\Longleftrightarrow\quad r\le\rs
       \quad\Longleftrightarrow\quad p\ge\ps.
\]
For the last equivalence we used $p=3(1-r)/(3-r)$ from \eqref{eq:r}.
At equality the $+\sqrt2$ eigenvectors give \eqref{eq:kernel}.
\end{proof}

By Lemma~\ref{lem:source}, $Y_{\rho_p}^{\otimes N}\succeq0$ for
$p\ge\ps$. Lemma~\ref{lem:covariance} and Proposition~\ref{prop:pure}
therefore prove \eqref{eq:target}. For the Strange target itself, setting
$r=1$ in \eqref{eq:source-test} gives eigenvalues $\pm\sqrt2/4$ on the
odd subspace. On the even subspace $Y_P$ vanishes on
$\operatorname{Sym}^2(S^\perp)$ and equals $I/2$ on its orthogonal
complement there. Thus $\norm{Y_P}_{\op}=1/2$, giving a fidelity bound
of $1/\sqrt2$ for one output. The kernel $L$ provides a sharper test.

\subsection{The sharp bound at the endpoint}
Let $\Pi_L$ be the projection onto the kernel in \eqref{eq:kernel}.
On the odd subspace the two anticommuting involutions $B,F$ give
$(B-F)^2=2I$, so
\[
          \Pi_L=\frac12 C_-\bigl(I+(B-F)/\sqrt2\bigr).
\]
We evaluate this same projection on the reflected operator of an
arbitrary one-qutrit state, without imposing any symmetry on the output.

\begin{proposition}\label{prop:optimal}
For every one-qutrit state $\sigma$ with $f=\Tr(P\sigma)$,
\begin{equation}\label{eq:witness}
 4\sqrt2 f(1-f)+1-2f-3f^2
   =4\sqrt2\,\Tr(\Pi_L Y_\sigma)
      +2\norm{E\sigma E-\tfrac{1-f}{2}E}_{\HS}^2.
\end{equation}
In particular $f\le\fs$ throughout $\mathcal B_1$, with equality only
for $\sigma=\rhos$.
\end{proposition}

\begin{proof}
Write $Z=C_-Y_\sigma C_-$ and $a=\Tr(A\sigma)=1-2f$.
Self-adjointness of $\RR$ and \eqref{eq:swap} give
\begin{align*}
 2\Tr Z  &=1-a^2,\\
 2\Tr FZ &=\Tr\bigl((F-CF)Y_\sigma\bigr)=\Tr(\sigma^2)-a,\\
 2\Tr BZ &=\Tr\bigl((B-A\otimes I)Y_\sigma\bigr)
           =a-\Tr(A\sigma A\sigma).
\end{align*}
With $x=f^2+\Tr((E\sigma E)^2)$ and $h=\norm{E\sigma\ket S}^2$, the
two parity blocks of $\sigma$ give
$\Tr(\sigma^2)=x+2h$ and $\Tr(A\sigma A\sigma)=x-2h$. Thus
\begin{equation}\label{eq:odd-pair}
          \Tr((B-F)Z)=a-x,\qquad \Tr((B+F)Z)=2h .
\end{equation}
It follows that $4\sqrt2\,\Tr(\Pi_L Y_\sigma)=\sqrt2(1-a^2)+2(a-x)$.
Substitution of $a=1-2f$ and $\Tr(E\sigma E)=1-f$ gives
\eqref{eq:witness}.

If $\sigma$ passes, both terms on the right of \eqref{eq:witness} are
nonnegative. The left side is a quadratic with unique positive root
$\fs$, so $f\le\fs$. Equality forces $E\sigma E=(1-f)E/2$ and
$\Tr(\Pi_L Z)=\norm{\Pi_L Z^{1/2}}_{\HS}^2=0$. The range of $Z$ then lies in the
$-\sqrt2$ eigenspace of $B-F$ on the odd subspace. There $B+F$
anticommutes with $B-F$ and hence maps this eigenspace into its
orthogonal complement. Thus $\Tr((B+F)Z)=0$. By \eqref{eq:odd-pair},
$h=0$, so $\sigma=\rhos$. This state passes by Lemma~\ref{lem:source}.
Linearity of $f$ extends the bound and uniqueness to $\mathcal B_1$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Apply Proposition~\ref{prop:optimal} to each refined successful branch
and average. Equality forces every positive-probability branch to output
$\rhos$. Its map $K$ then has full row rank since $\rhos$ has rank three.
If $p>\ps$, Lemma~\ref{lem:source} gives $Y_{\rho_p}^{\otimes N}\succ0$.
Its compression by $K^{\otimes2}$ is still positive definite, contradicting
\eqref{eq:covariance} and the nonzero kernel in \eqref{eq:kernel}.
Conversely, at $p=\ps$, keeping one input attains the bound.
\end{proof}

\section{Rigidity at the endpoint}\label{sec:rigidity}

For an optimal branch, the adjoint of the branch map embeds a single
qutrit into the input register. We first show that preservation of the
kernel $L$ forces a sum of single-site Strange projectors to act
nontrivially on the encoded qutrit. The stabilizer structure then forces
the entire qutrit to reside on one site.

\subsection{A consequence of the kernel}
Let $P_j$ denote $P$ acting on site $j$ and the identity elsewhere.
In the following lemma no stabilizer hypothesis is needed.

\begin{lemma}\label{lem:count}
Let $V\colon\CC^3\to\HH_N$ be injective and suppose that
\begin{equation}\label{eq:kernel-map}
              (V\otimes V)L\subseteq \ker(Y_{\rhos}^{\otimes N}).
\end{equation}
There exist a set $J\subseteq\{1,\ldots,N\}$ and an integer $k\ge0$ such
that
\begin{equation}\label{eq:count}
                \Bigl(\sum_{j\in J} P_j\Bigr)V=V(kI+P).
\end{equation}
\end{lemma}

\begin{proof}
Choose an orthonormal basis with labels $\mathcal I=\{S,e_1,e_2\}$,
where $e_1,e_2$ span $S^\perp$. At site $j$ take three independent
indeterminates $z_{j,b}$, $b\in\mathcal I$, and use the product covector
\[
       \ell(z)=\bigotimes_{j=1}^N
                  \Bigl(\sum_{b\in\mathcal I} z_{j,b}\bra b\Bigr).
\]
The product covector attaches a distinct monomial to each basis
string. Thus injectivity ensures that the $F_b(z)=\ell(z)V\ket b$
are nonzero polynomials, homogeneous of degree one in each group of
site variables. To count the occurrences of $S$ in a basis string, let
$\delta z$ scale $z_{j,S}$ by $\kappa$ at
every site, leaving the other variables fixed. The
covector $\ell(\delta z)\otimes\ell(z)$ annihilates the kernel on the
right of \eqref{eq:kernel-map}. Indeed, this kernel is the sum of the
subspaces with one specified paired site in $L$. At such a site the two terms
in \eqref{eq:kernel} give
$\kappa z_{j,S}z_{j,e}-\kappa z_{j,e}z_{j,S}=0$ for $e=e_1,e_2$. Evaluating the left side gives
\begin{equation}\label{eq:poly}
 F_S(\delta z)F_e(z)=\kappa F_e(\delta z)F_S(z)
                         \qquad(e=e_1,e_2).
\end{equation}

Let $G$ be a greatest common divisor of the three polynomials in
$\CC[z]$, and write $F_b=G H_b$. Cancelling $G(\delta z)G(z)$ in
\eqref{eq:poly} shows that the rational function
$h(z)=H_S(\delta z)/(\kappa H_S(z))$ satisfies
\[
          H_e(\delta z)=h(z) H_e(z),\qquad
          H_S(\delta z)=\kappa h(z) H_S(z).
\]
By unique factorization, the denominator of $h$ in lowest terms divides
all $H_b$, hence is constant. The substitution $\delta$ preserves total
degree, so $h$ itself is a nonzero constant. Each monomial with $k$
occurrences of an $S$ variable has eigenvalue $\kappa^k$ under $\delta$.
These eigenvalues are distinct because $0<\kappa<1$. It follows that
both $H_e$ have the same number $k$ of $S$ variables in each monomial,
and $H_S$ has $k+1$.

Finally, at any fixed site the least and greatest degrees in its variables
add under multiplication, since the extreme homogeneous parts have
nonzero product. Each $F_b$ has degree one at that site, so either $G$
uses the site or the $H_b$ do, exclusively. Let $J$ be the sites where
$G$ has degree zero. Each basis string in $V\ket b$ with nonzero coefficient
therefore has exactly $k+\mathbf1_{b=S}$ occurrences of $S$ on $J$.
This is \eqref{eq:count}.
\end{proof}

\subsection{Compression of Weyl operators}
We record the stabilizer fact needed to use \eqref{eq:count}.

\begin{lemma}\label{lem:compression}
For a refined stabilizer branch $K\colon\HH_N\to\CC^3$ of rank three,
$K\adj$ is proportional to an isometry $V$. For each physical Weyl
operator $T_a$, either $V\adj T_a V=0$ or $T_a$ preserves $\ran V$ and
$V\adj T_a V$ is a one-qutrit Weyl operator up to phase.
\end{lemma}

\begin{proof}
Adjoints of the elementary branch maps are again stabilizer branch maps
up to scalars. Such a map takes a pure stabilizer vector to zero or to
a multiple of another pure stabilizer vector. For a Pauli measurement
this follows by keeping the commuting generators and adjoining the
measured Pauli. More explicitly, a label outside the stabilizing subspace
commutes with a codimension-one subspace of it, and the new label restores
the dimension. A label inside the subspace has a deterministic outcome.
After a computational projection, deleting the fixed site removes its
one stabilizer generator.

Scale $K\adj$ to $V$ so that the vector
\[
             \ket\Phi=\frac1{\sqrt3}\sum_{j=0}^2\ket j\otimes V\ket j
\]
has norm one. It is a stabilizer vector since the maximally entangled
pair is stabilized by simultaneous shifts and opposite phases. Each Weyl
expectation in a stabilizer vector has modulus zero or one. Indeed a label
outside the stabilizing subspace fails to commute with some stabilizer,
forcing expectation zero. The reference marginal $(V\adj V)\trans/3$
has full rank. An expectation of modulus one for a nonidentity Weyl
would confine the marginal to a single proper eigenspace.
Orthogonality of the Weyl basis gives $V\adj V=I$.

If $V\adj T_a V\ne0$, some label $b$ satisfies
\[
       0\ne\frac13\Tr(T_b V\adj T_a V)
          =\bra\Phi(T_b\trans\otimes T_a)\ket\Phi.
\]
Since $T_{(q,z)}\trans=T_{(-q,z)}$, this expectation has modulus one.
But $(T_b\trans\otimes T_a)\ket\Phi$ is the same vectorization with
$V$ replaced by $T_a V T_b$. Hence $T_a V T_b=\eta V$ with $|\eta|=1$,
or $T_a V=\eta V T_{-b}$.
Cubing the intertwining relation gives $\eta^3=1$, proving both assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rigid}]
By Theorem~\ref{thm:main} and its proof, $p=\ps$ and every branch in
question has rank three and output $\rhos$. Choose $V$ as in
Lemma~\ref{lem:compression}. By \eqref{eq:covariance},
$(V\adj)^{\otimes2}Y_{\rhos}^{\otimes N}V^{\otimes2}$ is a positive
multiple of $Y_{\rhos}$. For $x\in L$ we therefore have
$\norm{(Y_{\rhos}^{\otimes N})^{1/2}V^{\otimes2}x}^2=0$.
This gives \eqref{eq:kernel-map}, so Lemma~\ref{lem:count} yields
\[
                  \sum_{j\in J} V\adj P_j V=kI+P .
\]
Consider the identity and the nonzero compressions of single-site Weyl
operators on sites in $J$. If they all commuted, their labels on the
encoded qutrit would lie in a single line of $\FF^2$. Their span contains
the left side of the display since $P=(I-A)/2$ and
$A=\frac13\sum_u T_u$. Yet the right side has coefficient $-1/6$ at each
of the eight nonzero Weyl labels. Thus two compressions fail to commute.

Both physical Weyl operators preserve $\ran V$, so their compressions
multiply as their restrictions do. Hence they too fail to commute and
must act on the same site $j$. Their independent labels
generate the full matrix algebra on that site. Let $M=(\bra0_j\otimes I)\ran V$.
Invariance under the matrix units $\ket0\bra i$ and $\ket i\bra0$ on
site $j$ gives both inclusions in $\ran V=\CC^3_j\otimes M$.
Since $\dim\ran V=3$, $M$ is a line. After putting $j$
first we have $V\ket x=U\adj\ket x\otimes\ket\alpha$ for a unitary $U$
and a unit vector $\ket\alpha$. Lemma~\ref{lem:compression} applied to
all Weyls on $j$ shows that $U$ is Clifford. Projecting the reference
and site $j$ in $\ket\Phi$ onto a computational basis vector with nonzero
amplitude shows that $\ket\alpha$ is a stabilizer state. Taking adjoints
gives \eqref{eq:forward}. Its output is $U\rhos U\adj=\rhos$, hence
$UPU\adj=P$. The same calculation proves the converse.
\end{proof}

\section{Exact return of a catalyst}\label{sec:catalyst}

Let $C$ be a register of $b$ qutrits supplied in a state $\xi$ independent
of the input $X$ and of any initial classical side information.
A complete stabilizer
instrument has outcome maps $\mathcal E_j$ with outputs on $O$ and $C$,
where $O$ is disjoint from $C$ and can be filled with a stabilizer state
on failure. We require
\begin{equation}\label{eq:return}
             \sum_j\Tr_O\mathcal E_j(X\otimes\xi)=\xi .
\end{equation}
The sum includes failures. The returned register may be correlated with
$O$ and with the record, and $b$ need not be bounded across protocols.

Luo applied catalytic closure to the earlier $3/5$ bound
\cite[Cor.~5]{LuoEarly}. We use the general principle from
\cite[Prop.~4 and Sec.~S4]{Luo}. For completeness we give a proof by
repeating a measurement, following the strategy of Ao, Philip and
Streltsov \cite[Prop.~1]{APS}. A second-moment estimate suffices here.

\begin{lemma}\label{lem:cancel}
If $X\in\mathcal B_n$ and \eqref{eq:return} holds, the conditional
state of the $\ell$-qutrit register $O$ on any event of positive
probability belongs to $\mathcal B_\ell$.
\end{lemma}

\begin{proof}
Suppose a success event of probability $q>0$ yields
$\sigma\notin\mathcal B_\ell$. By compactness and convexity there is a
Hermitian $H$ with $\Tr(H\sigma)>0$ and $\Tr(H\tau)\le0$ for all
$\tau\in\mathcal B_\ell$, after a scalar shift. A randomized Pauli
measurement on success can produce a real score of mean $\Tr(H\sigma)$.
Indeed the spectral projectors of Weyl operators span the Hermitian
matrices over the reals, since the Weyl operators span all matrices over
$\CC$. Write $H=\sum_j h_j D_j$ in these projectors and sample $j$
with probability $\pi_j>0$. Measure the corresponding Pauli and give
score $h_j/\pi_j$ for the outcome $D_j$ and zero otherwise. By rescaling
$H$ we may take all scores in $[-1,1]$. Assign zero on failure.

Repeat the complete protocol $t$ times with fresh inputs and fresh
randomness, keeping only the catalyst between trials and ignoring previous
records. Denote the scores by $X_i$ and their partial sums by $S_i$, with
$S_0=0$. Measuring $O$ and forgetting the outcome leaves the marginal
on $C$ unchanged. Hence by \eqref{eq:return}, starting from $\xi$ we have
the same unconditional catalyst marginal $\xi$ before each trial, and
\[
                  \mathbb E_\xi[S_t]=tq\,\Tr(H\sigma).
\]
Now run the same experiment starting with $\mu=I/3^b$. Conditional on
any history of positive probability, the current catalyst belongs to
$\mathcal B_b$ by Lemma~\ref{lem:covariance}. The next score has
nonpositive conditional mean by the same lemma. Writing $x_+=\max(x,0)$,
we have
\[
        (x+y)_+^2\le x_+^2+2x_+ y+y^2 .
\]
Apply this to $x=S_{i-1}$ and $y=X_i$ and take conditional expectations.
Since $|X_i|\le1$, iteration gives $\mathbb E_\mu[(S_t)_+^2]\le t$.
The expectation of any nonnegative function of the full record is a
positive linear functional of the initial catalyst state. Since
$\xi\preceq 3^b\mu$, Jensen's inequality and this comparison give
\[
       \bigl(tq\,\Tr(H\sigma)\bigr)^2
        \le \mathbb E_\xi[(S_t)_+^2]
        \le 3^b\mathbb E_\mu[(S_t)_+^2]\le 3^b t .
\]
The left side grows quadratically in $t$, a contradiction.
\end{proof}

\begin{theorem}\label{thm:catalyst}
Theorem~\ref{thm:main}, including its equality condition, remains true
with such a catalyst.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:cancel} gives both fidelity bounds and forces
$\sigma=\rhos$ at equality in \eqref{eq:fidelity}. We must still exclude
equality at $p>\ps$.

First, if $\zeta\in\mathcal B_s$ has fidelity $\fs$ on every site,
then $\zeta=\rhos^{\otimes s}$. For $s=1$ this is
Proposition~\ref{prop:optimal}. For $s>1$, measure any Pauli on the last
$s-1$ sites. Each conditional state of the first site belongs to
$\mathcal B_1$ by Lemma~\ref{lem:covariance}. Since their average attains
the maximum, each equals $\rhos$. For every spectral projector $D$ of
such a Pauli,
\[
 \Tr_{2,\ldots,s}\bigl((I\otimes D)\zeta\bigr)
        =\rhos\,\Tr\bigl((I\otimes D)\zeta\bigr).
\]
This also holds for outcomes of probability zero. As the projectors span
the Hermitian matrices, the first site factors out. Induction proves the
claim.

Suppose a protocol with $N$ inputs at $p>\ps$ has success probability
$q>0$ and attains $\fs$ on success. Repeat it $t$ times with fresh inputs,
keeping every successful output untouched. As before, the trials reuse
only the catalyst and ignore earlier records. Generate each of the $tN$
inputs from $\rhos$ by independently replacing it with $I/3$ with
probability $\lambda=\tfrac{p-\ps}{1-\ps}>0$. Record these choices,
including
the random basis states preparing $I/3$, and refine all other operations
and discards. The extra records do not influence the protocol.

Forgetting the extra records restores the original repeated experiment.
Thus the \emph{complete} protocol on $\rhos^{\otimes tN}$ satisfies
\eqref{eq:return}. Lemma~\ref{lem:cancel} applies to every event in the
enlarged record, even though \eqref{eq:return} need not hold conditional
on that event. Each trial still succeeds with probability $q$ and has
conditional fidelity $\fs$. Every refinement of its success event must
therefore attain $\fs$ on that output.

Choose $tq>2b$. Some pattern with $s>2b$ successes has positive probability,
since the expected count is $tq$. This pattern also occurs with positive
probability when all inputs are replaced. Indeed its probability for fixed
$\xi$ is a positive linear functional of the source register, and the
maximally mixed source has full support. The event of replacing all inputs
has probability $\lambda^{tN}>0$. Hence we may select a refined branch of
positive probability with this pattern and all inputs replaced.

On this branch the $s$ saved outputs belong jointly to $\mathcal B_s$.
The first part of the proof forces their state to be $\rhos^{\otimes s}$,
of rank $3^s$. Yet all actual source inputs are now fixed computational
basis states. The branch acts by a single linear map from the initial
catalyst to the outputs and the returned catalyst. The joint rank is at
most $\operatorname{rank}\xi\le3^b$. Tracing out $C$ multiplies rank by
at most $\dim C=3^b$, contradicting $s>2b$.
\end{proof}

The argument concerns the output state. The classification of branch
maps in Theorem~\ref{thm:rigid} is for protocols without a catalyst.

\section{Limits of linear mixing across copies}\label{sec:limits}

Can more copies in the test lower the bound $\ps$ in \eqref{eq:constants}? We consider invertible
linear maps on $V_n^k$ that commute with applying the same symplectic
transformation to all $k$ copies. Such a map acts by a single matrix
$R\in\mathrm{GL}_k(\FF)$ on the copy index, identically on every
phase-space coordinate. Indeed each block $V_n\to V_n$ commutes with
every symplectic transvection $x\mapsto x+[x,w]w$. It therefore preserves
the image of each transvection minus the identity, hence every line.
A linear map preserving every line is scalar, as is seen by considering
two independent vectors and their sum.

\subsection{A family of positivity tests}
For such a matrix $R$, reconstruct the operator
\begin{equation}\label{eq:mix}
 \Omega_R(X)=\sum_{a\in V_n^k}
       \Bigl(\prod_{i=1}^k W_X(a_i)\Bigr)
       \bigotimes_{j=1}^k A_{(Ra)_j}.
\end{equation}
Its characteristic function at $u$ is
$\prod_i\chi_X((R\trans u)_i)$ by \eqref{eq:wigner}. To express positivity
in terms of $\chi_X$, let $G$ be any symmetric $k\times k$ matrix
over $\FF$. For $u,v\in V_n^k$ define
\begin{equation}\label{eq:test}
 \phi_G(u,v)=-\tfrac12\sum_{i,j}G_{ij}[u_i,v_j],\qquad
 M_G(X)_{u,v}=\omega^{\phi_G(u,v)}\prod_{i=1}^k\chi_X(v_i-u_i).
\end{equation}
Write $\mathcal P_G(n)$ for the states satisfying $M_G(X)\succeq0$.

For Hermitian $X$ the test with $k=1$, $G=(1)$ is precisely positivity
of $X$, a finite quantum Bochner criterion \cite{DF}. By the Weyl law
$T_u\adj T_v=\omega^{-[u,v]/2}T_{v-u}$, its quadratic form
at $c$ equals $\Tr(XD_c\adj D_c)$, where $D_c=\sum_u c_u T_u$ ranges over
all matrices. Apply this observation on $nk$ qutrits to $\Omega_R(X)$
and change the row and column labels to $R\trans u,R\trans v$.
The symplectic pairing acquires the matrix $R^{-1}(R\trans)^{-1}$, so
\begin{equation}\label{eq:gram}
       \Omega_R(X)\succeq0\quad\Longleftrightarrow\quad
       M_{(R\trans R)^{-1}}(X)\succeq0 .
\end{equation}
In particular reflection corresponds to
\[
       R=\begin{pmatrix}-1&-1\\0&1\end{pmatrix},\qquad
       G_{\mathrm{ref}}=\begin{pmatrix}-1&-1\\-1&1\end{pmatrix}.
\]
We allow singular $G$ in \eqref{eq:test} because restricting to fewer
copies gives principal submatrices of $G$, which may be singular.

\subsection{The earlier two-copy test}
Let $G_+$ be the two-by-two all-ones matrix. Its condition is the test
of de Silva and Zurel
\cite[Eq.~(3.4)]{DZ}. To see this, put
\[
 X_w=\sum_{a\in V_n} W_X(a)W_X(a+w)A_a,\qquad
 D_{u,v}=T_{u+v}\otimes\diag_{w\in V_n}(\omega^{[v,w]}).
\]
Let $\{\ket w:w\in V_n\}$ be the standard basis of $\CC^{V_n}$.
Pairing $D_{u,v}$ with the block diagonal operator
$\sum_w X_w\otimes\proj w$ gives
\[
 \sum_{a,w}W_X(a)W_X(a+w)\omega^{[u,a]+[v,a+w]}
             =\chi_X(u)\chi_X(v).
\] Moreover,
\[
       D_{u,v}\adj D_{r,t}
           =\omega^{-[u+v,r+t]/2}D_{r-u,t-v}.
\]
This gives precisely the phase in \eqref{eq:test} for $G_+$. Since
$u+v$ and $v$ range independently, the $D_{u,v}$ span the full block
diagonal algebra by Fourier inversion. The quadratic form argument gives
$M_{G_+}(X)\succeq0$ if and only if $X_w\succeq0$ for every $w$. In the coordinates
of \eqref{eq:phase}, let $\tau(q,z)=(q,-z)$. The block in
\cite[Eq.~(3.4)]{DZ} indexed by $\tau w$ is
\[
 \sum_x W_X(x+w)W_X(x-w) A_{\tau x}
      = T_{-\tau w} X_w\trans T_{-\tau w}\adj,
\]
by setting $a=x+w$ and using $2w=-w$ and $A_x\trans=A_{\tau x}$.
Thus $\mathcal C_1=\conv\mathcal P_{G_+}(1)$.

\subsection{Closure and the reduction to two copies}

\begin{lemma}\label{lem:g-closure}
For fixed $G$, the classes $\mathcal P_G(n)$ are closed under tensor
products and normalized refined stabilizer branches.
\end{lemma}

\begin{proof}
Products give tensor products of the matrices in \eqref{eq:test} up to
reordering. Clifford conjugation permutes their indices and conjugates
by a diagonal unitary, by the symplectic action and the character in
the transformation of $T_u$. For $\proj0$ the characteristic function
is $\mathbf1_{q=0}$. Thus the matrix splits into blocks indexed by fixed
position tuples. In the block with position
tuple $q$ the entry for momenta $z,z'$ is
$\omega^{(z'-z)\trans Gq/2}$, giving a positive rank-one matrix.

For a projection $X'=\bra0 X\ket0$ the characteristic function is
$\chi_{X'}(u)=3^{-1}\sum_z\chi_X((0,z),u)$. Using the map
\[
       B_0\ket u=3^{-k}\sum_{z\in\FF^k}\ket{((0,z),u)}
\]
with the measured site written first in each copy, we obtain
$M_G(X')=B_0\adj M_G(X) B_0$. The extra phase vanishes on the momentum
subspace, and each difference of two momentum tuples occurs $3^k$ times.
Other outcomes follow by displacement, and normalization of a branch
of probability $t$ multiplies the matrix by $t^{-k}$. The convex hulls
are therefore closed under conditioning by the argument of
Lemma~\ref{lem:covariance}.
\end{proof}

The tests for $G$ and $-G$ are equivalent for Hermitian inputs by
complex conjugation and simultaneous negation of the row and column
labels. If $G$ is diagonal with nonzero diagonal entries, its matrix
$M_G(X)$ is a tensor product of one-copy matrices for $G=(1)$ and
$G=(-1)$. Such a test is passed by every state. For the remaining matrices we can bound fidelity by
restricting to one or two copies.

\begin{theorem}\label{thm:limit}
Let $k\ge1$ and $G=G\trans\in\FF^{k\times k}$. If $G$ has a zero
diagonal entry or a nonzero off-diagonal entry, then
\[
            \max_{X\in\conv\mathcal P_G(1)}\Tr(PX)\le\fs .
\]
Equality holds for $G=G_{\mathrm{ref}}$.
\end{theorem}

\begin{proof}
By linearity it suffices to treat $X\in\mathcal P_G(1)$. Setting any
subset of the copy labels to zero in rows and columns gives the test for
the remaining principal submatrix of $G$, since $\chi_X(0)=1$.
Write $W=W_X$. If a diagonal entry is zero, the corresponding one-copy
matrix is the convolution matrix $\chi_X(v-u)$. Its eigenvalues are
$9W(a)$, with eigenvectors $(\omega^{-[u,a]})_{u\in V_1}$ by Fourier
inversion. Nonnegativity implies
$\Tr(PX)=(1-3W(0))/2\le1/2$.

Suppose all diagonal entries are nonzero and choose a nonzero off-diagonal
entry. If the two diagonal entries of this pair are opposite, negating
$G$ and interchanging the two copies as needed gives $G_{\mathrm{ref}}$ on
the pair. Proposition~\ref{prop:optimal} applies.

For equal diagonal entries, the relevant principal matrix reduces to
\[
                    G_s=\begin{pmatrix}1&s\\s&1\end{pmatrix},
                         \qquad s\in\{1,-1\}.
\]
We prove the stronger bound $3/5$ for both signs. If
$W(0)\ge0$ the preceding fidelity formula already
suffices. Hence write $W(0)=-h<0$. For any line $\ell$ through the origin of $\FF^2$, restrict
the two-copy matrix to the subgroup
\[
           H=\{(u,v)\in V_1^2:u+sv\in\ell\}.
\]
For two labels in $H$, the exponent $\phi_{G_s}$ vanishes because
$\ell$ is isotropic. Using the direct sum of the symplectic pairings,
write $d_a(r)=\omega^{-[r,a]}$ for $r\in H$, $a\in V_1^2$. The
restricted matrix is therefore
\[
            \sum_{a=(x,y)\in V_1^2}W(x)W(y)\,d_a d_a\adj .
\]
The vectors $d_a$ are orthogonal unless their labels differ by an element
of $H^\perp$, in which case they coincide. Here
$H^\perp=\{(t,st):t\in\ell\}$, since these three elements annihilate
$H$ and $|H|=27$. Positivity therefore requires
\begin{equation}\label{eq:lines}
                \sum_{t\in\ell}W(x+t)W(y+st)\ge0
                        \qquad(x,y\in V_1).
\end{equation}

Write $\ell=\{0,w,-w\}$, choosing $w$ so that $a=W(w)\ge b=W(-w)$.
We have $a+b\ge h$ because $\sum_{t\in\ell}W(t)$ is the expectation of
the projector $\frac13\sum_{t\in\ell}T_t$ by \eqref{eq:wigner}.
If $s=1$, use $(x,y)=(0,w)$ in \eqref{eq:lines} to obtain
$ab\ge h(a+b)$. Since $4ab\le(a+b)^2$, this gives $a+b\ge4h$.
If $s=-1$, the choices $(0,0)$ and $(0,w)$ give
\[
                     h^2+2ab\ge0,\qquad b^2\ge2ha .
\]
Here $a\ge h/2$, so $|b|\ge h$. The possibility $b\le-h$ would force
$a\ge2h$ and violate the first inequality. Hence $b>0$, and
$b^2\ge2ha\ge2hb$ gives $b\ge2h$. Again $a+b\ge4h$.

The four lines partition the eight nonzero points into pairs. Summing
gives $1+h\ge16h$, whence $\Tr(PX)=(1+3h)/2\le3/5$.
This proves the bound in all cases. Lemma~\ref{lem:source} gives attainment
for reflection, and $\Tr(P\rho_p)>\fs$ for $p<\ps$.
\end{proof}

\subsection{Comparison on the depolarizing line}
For $G_+$ the proof gives $\Tr(PX)\le3/5$ on $\mathcal C_1$.
To see attainment directly, let $X=\rho_{3/5}$ and $y=2/15$. Then
$W_X(0)=-y/2$ and $W_X(a)=y$ elsewhere. The blocks of the earlier test are
\[
          X_0=y^2(3I-\tfrac34 A),\qquad
          X_w=y^2\bigl(3I-\tfrac32(A+A_{-w})\bigr)\quad(w\ne0).
\]
They are positive semidefinite because each $A_u$ is a Hermitian
involution. Thus $\rho_{3/5}\in\mathcal C_1$. Adding noise and applying
Lemma~\ref{lem:g-closure} recovers the fidelity ceiling $3/5$ for $p\ge3/5$.

For $p\ge3/4$ the source in \eqref{eq:source} has a nonnegative Wigner
function and passes the test $G=(0)$. Combining this case with the
two-copy bounds gives
\[
 F_{\mathrm{opt}}(p)\le
 \begin{cases}
    \fs & \ps\le p<3/5,\\
    3/5 & 3/5\le p<3/4,\\
    1/2 & 3/4\le p\le1 .
 \end{cases}
\]
Keeping one input attains the first two bounds at the respective left
endpoints. Preparing $\ket1$ attains the last bound throughout its interval.

For $p<\ps$ the input fidelity $1-2p/3$ exceeds $\fs$. By
Theorem~\ref{thm:limit} and \eqref{eq:gram}, every nontrivial test of
the form \eqref{eq:mix} then excludes $\rho_p$ even from the convex hull
of its passing states. The same holds for any tensor power, since
discarding all but one copy preserves the convex hull. Whether one can
distill Strange states at noise levels approaching $\ps$ from below
remains open.


\begin{thebibliography}{10}
\raggedright

\bibitem{APS}
J.~Ao, A.~Philip and A.~Streltsov,
\emph{Equivalence of correlated catalytic and marginal asymptotic
transformations in quantum resource theories},
\href{https://arxiv.org/abs/2611.06573v1}{arXiv:2611.06573v1}~(2026).

\bibitem{BK}
S.~Bravyi and A.~Kitaev,
\emph{Universal quantum computation with ideal Clifford gates and noisy
ancillas}, \href{https://doi.org/10.1103/PhysRevA.71.022316}{Phys. Rev. A
\textbf{71} (2005), 022316}.

\bibitem{DF}
N.~Dangniam and C.~Ferrie,
\emph{Quantum Bochner's theorem for phase spaces built on projective
representations}, \href{https://doi.org/10.1088/1751-8113/48/11/115305}{J. Phys. A
\textbf{48} (2015), 115305}.

\bibitem{Delfosse}
N.~Delfosse, C.~Okay, J.~Bermejo-Vega, D.~E.~Browne and R.~Raussendorf,
\emph{Equivalence between contextuality and negativity of the Wigner
function for qudits}, \href{https://doi.org/10.1088/1367-2630/aa8fe3}{New J. Phys.
\textbf{19} (2017), 123024}.

\bibitem{DZ}
N.~de Silva and M.~Zurel,
\emph{Contextuality is not sufficient for magic state distillation},
\href{https://arxiv.org/abs/2612.01428v1}{arXiv:2612.01428v1}~(2026).

\bibitem{Gross}
D.~Gross,
\emph{Hudson's theorem for finite-dimensional quantum systems},
\href{https://doi.org/10.1063/1.2393152}{J. Math. Phys.
\textbf{47} (2006), 122107}.

\bibitem{Howard}
M.~Howard, J.~Wallman, V.~Veitch and J.~Emerson,
\emph{Contextuality supplies the `magic' for quantum computation},
\href{https://doi.org/10.1038/nature13460}{Nature
\textbf{510} (2014), 351--355}.

\bibitem{KEK}
J.~Kitzinger, J.~Eisert and R.~Kunjwal,
\emph{Bound magic in multi-qubit systems},
\href{https://arxiv.org/abs/2611.34872v1}{arXiv:2611.34872v1}~(2026).

\bibitem{LuoEarly}
Y.~Luo,
\emph{Wigner-negative bound magic under exact correlated catalysis},
\href{https://arxiv.org/abs/2611.41046v2}{arXiv:2611.41046v2}~(2026).

\bibitem{Luo}
Y.~Luo,
\emph{Wigner-negative bound magic states under exact correlated catalysis},
\href{https://arxiv.org/abs/2611.41046v4}{arXiv:2611.41046v4}~(2026).

\bibitem{Golay}
S.~Prakash,
\emph{Magic state distillation with the ternary Golay code},
\href{https://doi.org/10.1098/rspa.2020.0187}{Proc. R. Soc. A
\textbf{476} (2020), 20200187}.

\bibitem{activation}
S.~Prakash,
\emph{Contextuality suffices for quantum computation with noncontextual
ancillas},
\href{https://arxiv.org/abs/2612.13818v1}{arXiv:2612.13818v1}~(2026).

\bibitem{PZ}
S.~Prakash and M.~Zurel,
\emph{Applications of invariant theory for CSS codes},
\href{https://arxiv.org/abs/2612.22713v1}{arXiv:2612.22713v1}~(2026).

\bibitem{VFGE}
V.~Veitch, C.~Ferrie, D.~Gross and J.~Emerson,
\emph{Negative quasi-probability as a resource for quantum computation},
\href{https://doi.org/10.1088/1367-2630/14/11/113011}{New J. Phys.
\textbf{14} (2012), 113011}.

\bibitem{VMGE}
V.~Veitch, S.~A.~Hamed Mousavian, D.~Gottesman and J.~Emerson,
\emph{The resource theory of stabilizer quantum computation},
\href{https://doi.org/10.1088/1367-2630/16/1/013009}{New J. Phys.
\textbf{16} (2014), 013009}.

\end{thebibliography}
\end{document}